\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1.08in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\WD}{WD}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\Rea}{Re}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Fss}{\mathrm{F\text{-}ss}}
\newcommand{\sll}{\mathrm{SL}_2}
\title{The Rightmost Finite Euler Poles and a Fourfold\\
 Weight--Monodromy Criterion}
\author{An Ju}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Fix a coefficient prime for the actual cohomology of a smooth
projective variety over a number field. After one finite extension
trivializing finite Weil inertia, let $D$ be the maximum absolute
deviation of the center weights of its local monodromy strings from
their cohomological degrees. We show that the complete finite
L-function of the middle, Tate-twisted cohomology of the $2s$-fold
self-product has rightmost pole real part exactly $sD$, whenever
$sD>1$. In particular, holomorphy throughout $\Rea z>1$ for the
single fourfold self-product is equivalent to weight--monodromy
in all degrees and at all finite places for the fixed coefficient
prime. We also describe the multiplicities at the local right edge
and recover the maximum deviation over each rational prime from
the complete right-half-plane pole divisor. This is a finite-power
quantitative refinement of the established tensor-power
weight--monodromy criterion; it does not establish the holomorphy
or the conjecture in general. No reciprocity hypothesis or analytic
continuation across the line $\Rea z=1$ is needed.
\end{abstract}

\section{Introduction}

A basic implication of weight--monodromy is that the bad finite
Euler factors of cohomological degree $i$ have their poles in
$\Rea z\leq i/2$. The good Euler product is absolutely convergent
in $\Rea z>1+i/2$. See Serre \cite[Sections~1.3, 2.3, 4.1]{Serre}
for the local weight conjecture and the complete finite product,
and Scholze \cite[Section~9, pp.~308--309]{Scholze} for the pole
observation.

The classical tensor-power criterion makes the relation to
weight--monodromy precise. Scholze \cite[Lemma~9.5]{Scholze}
states that after inertia acts unipotently, purity of weight $i$
is equivalent to bounding the weights on the inertia invariants
of every power of the representation and every power of its dual
by the corresponding expected weights. This is used in the
context of Deligne's semicontinuity of weights. In fact,
Deligne's original curve argument already uses the square
and its dual to test the primitive monodromy weights
(\cite[proof of Theorem~1.8.4, p.~176]{Deligne}).
Its preceding Lemma~1.8.1, p.~175, uses tensor powers
to sharpen the analytic pole bound. The related
criterion of K.~Ito and Zou \cite[Lemma~4.3]{ItoZou} detects
purity from purity of the actual tensor square, including all
monodromy grades.

Here we give a finite quantitative version using just kernel
weights and an exact formula for their maximum on a single
cohomological object. The square and its tensor powers are
natural because their middle cohomology contains actual
endomorphism representations. The fourth self-product is
sufficient to move every possible nonzero defect strictly
into the half-plane of convergence of the good, weight-zero
Euler product. Within that half-plane there are no zeros
that could cancel a local pole. In addition to the exact
rightmost line, its pole orders can be grouped by rational
prime using the incommensurability of the logarithms of
different primes. No assertion about the general truth of
the required complete finite holomorphy is intended.

\section{Actual local data}

Let $X/K$ be smooth projective geometrically connected of
dimension $d$ over a number field. Fix a rational prime $\ell$.
For $0\leq i\leq 2d$ write
\[
   V_i=H^i_{\mathrm{et}}(X_{\overline K},\Q_\ell),\qquad
   D_i(v)=\WD(V_i|_{G_{K_v}})^{\Fss}.
\]
The latter is the actual Weil--Deligne representation with
Frobenius semisimplified and with its actual nilpotent operator
retained. At places over $\ell$ it is constructed using the
potentially semistable realization of smooth proper cohomology.
We use geometric Frobenius $F$, so $FNF^{-1}=q_v^{-1}N$
and the Tate twist $(1)$ multiplies $F$ by $q_v^{-1}$.
Fix one comparison $\overline{\Q}_\ell\simeq\C$.

We need the known mixed-weight property, not the
weight--monodromy conjecture: the eigenvalues of the semisimple
Weil Frobenius are Weil numbers of some \emph{integral} weights.
At places away from $\ell$ this follows from the weight spectral
sequence of Rapoport--Zink and de Jong's alterations; see
Flach--Morin \cite[Section~10.1, Lemma~12, pp.~74--75]{FM}.
At places over $\ell$, the analogous statement for $D_{\mathrm{pst}}$
is explicitly recorded in \cite[Section~10.2, p.~81]{FM},
before their Conjecture~6. To recall its geometric justification,
for a strictly semistable proper model use Tsuji's comparison
with log-crystalline cohomology and the spectral sequence of
Mokrane; see T.~Ito \cite[Section~6.5, (6.4)]{Ito}.
The smooth proper strata have integral Weil weights by the
finite-field weight theorem. The actual cohomology, being
filtered by subquotients of these terms, has integral eigenweights
without assuming the monodromy filtration pure. For general
$X$ a proper generically finite alteration by a strictly
semistable variety after finite local extension
\cite[Theorem~6.5]{deJong}, followed by pullback and trace
divided by the degree, exhibits the cohomology as a direct
summand. The potentially semistable functor preserves this
splitting. At the coefficient prime the actual Frobenius is
understood with its residue-degree linearization, not the
semilinear period-module operator alone. No semistable model
for $X$ itself is assumed.

Choose a single finite extension $L/K$ such that for every
finite place $w$ of $L$ and every $i$, the finite Weil-inertial
representation underlying $D_i(w)$ is trivial. Such an
extension exists. Outside a fixed finite set the cohomology
has good reduction and is unramified. At each remaining
place, finitely many finite Weil-inertial representations
are simultaneously trivialized by a finite local extension.
One global finite Galois extension whose completions contain
the respective local extensions exists by weak approximation
and Krasner's lemma. At the coefficient prime this
trivialization concerns the finite Weil part, not the actual
$p$-adic inertia action. The cohomology of $X_L$ is the
restriction of the original cohomology. We keep $\ell$ fixed
throughout; $L$ may depend on it.

At a place $w$ of $L$, let $q=q_w$. After enlarging coefficients
to an algebraic closure the local $D_i(w)$ is a sum of
unramified monodromy strings. A string of length $m$ with
center scalar $a$ has successive Frobenius eigenvalues
\[
 aq^{(m-1)/2},\quad aq^{(m-3)/2},\quad\ldots,\quad
 aq^{-(m-1)/2},
\]
with the nilpotent operator taking each vector to the next,
until the last one. This is the usual Jordan string
decomposition compatible with the semisimple Frobenius and
the relation $FNF^{-1}=q^{-1}N$. Its center weight $h$
satisfies $|a|=q^{h/2}$. By the known mixed-weight property
$h$ is an integer. The normalized monodromy grades of this
string have weights $h+m-1,h+m-3,\ldots,h-(m-1)$;
thus it is pure of weight $h$.

Define
\[
    D_w=\max_{i,\,\text{strings of }D_i(w)}|h-i|,
     \qquad D=\max_{w\ \mathrm{finite}}D_w.
\]
The integers $D_w,D$ are nonnegative; all but finitely many
$D_w$ vanish. Weight--monodromy for the fixed realization
is exactly $D=0$.

These normalized center weights and string lengths do not change
under further finite extension once finite Weil inertia is trivial:
the Frobenius is replaced by a power, the residue cardinality
is raised to the same power, and the nilpotent operator may
be rescaled by a nonzero scalar. The chosen strings still
decompose the restricted representation even if some scalar
eigenvalues become equal. In particular the maximum is unchanged
by passing to a larger such $L$. Taking composita shows its
independence of the choice of inertial-trivializing extension.
Purity also descends through finite extension (compare
Taylor--Yoshida \cite[Lemma~1.4(2)]{TY}), so $D=0$ is equivalent
to weight--monodromy on the original $K$. The same observations
apply to the local values over each place of $K$.

Finally, Poincar\'e duality and hard Lefschetz with a hyperplane
class defined over $K$ give $V_i\simeq V_i^\vee(-i)$
as actual Galois representations. The actual Weil--Deligne
functor and Frobenius semisimplification preserve these
identities. Every string of center $h$ and length $m$ therefore
has a partner of the same length and center $2i-h$, with
multiplicities. In particular the largest positive deviation
among the strings in all degrees equals $D_w$ if $D_w>0$.

\section{The exact local right edge}

For each positive integer $s$ let
\[
 Z_s=H^{2sd}_{\mathrm{et}}((X^{2s})_{\overline K},\Q_\ell)(sd).
\]
These are actual weight-zero cohomological representations.
In particular
\begin{equation}
   Z_1\simeq\bigoplus_i\End(V_i),\qquad
   Z_1^{\otimes s}\text{ is a direct summand of }Z_s .
   \label{eq:direct}
\end{equation}
The first identity is K\"unneth with Poincar\'e duality and the
second is K\"unneth after grouping the $2s$ factors into pairs.
The statements concern representations, not algebraicity
of their K\"unneth projectors.

\begin{proposition}\label{prop:local}
After the finite extension $L/K$ chosen above, for every
finite $w$ of $L$ and every positive integer $s$,
\begin{equation}
 \max_{\lambda}\log_{q_w}|\lambda|=sD_w, \label{eq:max}
\end{equation}
where the maximum is over the Frobenius eigenvalues on
$(\ker N)^I$ in the actual Frobenius-semisimplified
Weil--Deligne representation of $Z_s|_{G_{L_w}}$.
Equivalently the rightmost line of poles of its finite
local Euler factor is $\Rea z=sD_w$.
\end{proposition}

\begin{proof}
Write $q=q_w$. Each K\"unneth summand of $Z_s$ is a tensor
of $2s$ cohomological representations of degrees
$i_1+\cdots+i_{2s}=2sd$, twisted by $(sd)$. Choose a string
in each factor. An individual length-$m$ string can be
modeled by $\Sym^{m-1}(\overline{\Q}_\ell^2)$ with $N$
the lowering operator and Frobenius equal to its center
scalar $a$ times $\mathrm{diag}(q^{1/2},q^{-1/2})$
acting in this symmetric power. This follows by normalizing
a Jordan basis for the string.

On the tensor of the selected strings, the center scalar
after twisting is $q^{-sd}\prod_j a_j$, of weight
\[
 \sum_j h_j-2sd=\sum_j(h_j-i_j)\leq 2sD_w .
\]
In characteristic zero the tensor of symmetric powers
decomposes into irreducible representations $\Sym^b$ of
$\sll$, $b\geq 0$. In each the kernel of the lowering operator
has weight $-b$, so its Frobenius contributes the additional
scalar $q^{-b/2}$. The total kernel eigenvalue therefore has
weight at most $2sD_w$. Since the finite Weil-inertial
representation is trivial, this proves the bound in
\eqref{eq:max} without any additional loss from inertia.

For attainment when $D_w=0$, the trivial line
$\End(V_0)\subset Z_1$ and its powers suffice.
Otherwise choose a string of $D_i(w)$ with deviation
$+D_w$. Its partner from duality has deviation $-D_w$
and the same length. Consider the linear map from
the latter string to the former identifying their normalized
ordered Jordan bases. This is nonzero and commutes with
the two nilpotent operators. As an element of $\End D_i(w)$
it is an eigenvector of conjugation by Frobenius, of
eigenvalue $a_+/a_-$ and absolute value $q^{D_w}$.
It lies in the actual monodromy kernel; the finite Weil inertia
is trivial. By \eqref{eq:direct} its $s$-fold tensor gives
the desired eigenvalue of magnitude $q^{sD_w}$.
A finite Euler factor is an inverse determinant
$\det(1-q^{-z}F\mid (\ker N)^I)^{-1}$; any nonzero
eigenvalue of absolute value $q^c$ produces a vertical
arithmetic progression of poles with real part $c$.
\end{proof}

\begin{remark}[The top local multiplicities]\label{rem:top}
The proof gives more than \eqref{eq:max}.
Choose distinct labels for repeated strings and take
ordered $2s$-tuples of strings in degrees $i_j$ summing to
$2sd$, with \emph{each} center deviation $h_j-i_j=D_w$.
For each such tuple, with lengths $m_j$ and center scalars
$a_j$, the eigenvalue at the right edge is
\[
       q_w^{-sd}\prod_{j=1}^{2s}a_j
       \quad\text{with multiplicity}\quad
       \dim\left(\bigotimes_{j=1}^{2s}
         \Sym^{m_j-1}(\overline{\Q}_\ell^2)\right)^{\sll}.
\]
Take the multiset union, adding multiplicities of equal
eigenvalues. Indeed equality in the upper bound requires
both that every deviation attain $D_w$ and that the
irreducible $\sll$ summand have $b=0$. This proves the
formula without assuming that any of the phases are distinct.
\end{remark}

This calculation also makes explicit, in the mixed-weight
setting here, the square test underlying Deligne's
proof of \cite[Theorem~1.8.4]{Deligne} and the
linear statement in Scholze \cite[Lemma~9.5]{Scholze}: once
finite Weil inertia has been removed, the kernel-weight
tests on $V^{\otimes2}$ and $(V^\vee)^{\otimes2}$ already
suffice. The self-tensor of any length-$m$ string contains
the trivial $\sll$ representation and therefore a kernel
eigenvalue of center weight doubled. A positive center
deviation is detected by the original string and a
negative one by its dual. Conversely a pure representation
has the stated kernel bounds by the same decomposition.
For the geometric selfdual setting above, we have moreover
packaged the maxima of all degrees into $Z_1$.

\section{The fourfold analytic criterion}

Let $S$ contain the bad reduction places of $X_L$ and the
places of $L$ above $\ell$. For the fixed actual realization,
define the \emph{complete finite} cohomological Euler product
\begin{equation}
 \mathcal{L}_{s,L,\ell}(z)=
 L^S(Z_s|_{G_L},z)\prod_{w\in S}
 L\bigl(z,\WD(Z_s|_{G_{L_w}})^{\Fss}\bigr).
 \label{eq:complete}
\end{equation}
This is one cohomological degree, not the alternating zeta
function and not an archimedean-completed L-function. No
assertion of compatibility of the bad finite factors
across coefficient primes is needed.

The good Euler roots have absolute value one. Absolute
convergence of the logarithmic series of the good Euler
product on $\Rea z>1$, uniformly on compact subsets, gives
a holomorphic nonvanishing function there. The remaining
finitely many local factors are inverse polynomials and
have no zeros. Thus \eqref{eq:complete} defines a meromorphic
function throughout that open half-plane, and no pole of
one of its finite factors can be canceled there by any
other factor. This uses no automorphy or continuation
to the boundary.

\begin{theorem}\label{thm:main}
Suppose $L/K$ has been chosen for the fixed coefficient
prime as in Section~2.
\begin{enumerate}
 \item For each $s\geq 1$ with $sD>1$, the largest real
 part of a pole of $\mathcal{L}_{s,L,\ell}$ in $\Rea z>1$
 is exactly $sD$. If $sD\leq 1$ it is holomorphic there.
 \item The weight--monodromy conjecture in every
 cohomological degree and at every finite place of $X/K$
 at the fixed coefficient prime $\ell$ is equivalent to
 holomorphy of the single complete finite L-function of
 \[
 H^{4d}_{\mathrm{et}}((X^4)_{\overline K},\Q_\ell)(2d)
      \quad\text{over }L
 \]
 throughout $\Rea z>1$. In case weight--monodromy fails,
 its rightmost pole real part is the integer $2D\geq 2$.
\end{enumerate}
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:local} the right edge of the
factor at each finite place is exactly $sD_w$.
The noncancellation in the open half-plane gives (1).
The integrality of $D$ shows that $2D>1$ whenever
$D\neq 0$, so (2) follows from (1) and the descent of
purity to $K$.
\end{proof}

In particular this is a right-half-plane criterion, not
merely a test at the real point $1$. It does not require
positive-weight eigenvalues to be real or to differ from
powers of $q_w$ by roots of unity: their complex phases
only shift their pole progressions vertically. One square
$Z_1$ already reads the maximum $D_w$ locally, but when
$D_w=1$ that line can meet the boundary of convergence of
the good Euler product. The fourfold self-product avoids
any question of cancellation on this boundary.

The extra finite base extension can be expressed over the
original $K$ by a finite permutation twist. For
$P_L=\Ind_{G_L}^{G_K}\mathbf{1}$, Artin formalism identifies
$\mathcal L_{s,L,\ell}$ with the complete finite L-function
of $Z_s\otimes P_L$ over $K$. Locally this is the standard
induction identity for Weil--Deligne Euler factors.
The finite permutation representations have trivial
monodromy and are unchanged as Weil representations by
the Weil--Deligne construction (also at $\ell$).
By tensor compatibility the monodromy kernel of the
twist is the kernel of $Z_s$ tensored with the permutation
representation. The ordinary Weil Artin induction
formula for the determinant on inertia invariants then
gives the product over places of $L$ above each place
of $K$.
Equivalently, regard $(X^{2s})_L$ as a smooth projective
variety over $K$, by composing with
$\operatorname{Spec} L\to\operatorname{Spec} K$.
Its actual cohomology in the indicated degree is the
induced representation. It need not be geometrically
connected.

The finite-inertia condition is not redundant at the level
of abstract local representations. For example take a
nontrivial finite character $\chi$ of inertia of order
greater than four, extended to a finite Weil character
(for instance choose a tame order dividing $q-1$).
Let $D$ be the direct sum of $\chi|\cdot|^{-1/2}$ and
$\chi^{-1}|\cdot|^{1/2}$ with $N=0$ and expected weight
zero, where $|F|=q^{-1}$. This is selfdual, with deviations
$+1$ and $-1$. Yet the inertia invariants of its fourth
tensor power have weight zero: for trivial inertia the
total exponent of $\chi$ among $-4,-2,0,2,4$ must be
zero, requiring equal numbers of the two summands.
The same is true of $\End(D)^{\otimes2}$.
After removing finite inertia the positive edge is
visible. This is an abstract linear representation,
\emph{not} a geometric counterexample to weight--monodromy.

\section{Recovering individual rational-prime maxima}

The full pole divisor of \eqref{eq:complete} in the open
half-plane contains more information than its rightmost
line. For a rational prime $p$, let $\mathcal P_p(z)$ denote
the sum of the pole orders of the finite factors at
places $w\mid p$, set to zero at regular points.

\begin{proposition}\label{prop:period}
For every $z_0$ with $\Rea z_0>1$,
\begin{equation}
 \mathcal P_p(z_0)=
 \lim_{|k|\to\infty}
   \operatorname{pord}_{z=z_0+2\pi i k/\log p}
                \mathcal{L}_{s,L,\ell}(z),
 \label{eq:period}
\end{equation}
and the limit is eventually constant. In particular the
global pole divisor on $\Rea z>1$ determines the sum of
all its local pole divisors above each rational prime
separately.
\end{proposition}
\begin{proof}
For $w\mid p$ one has $q_w=p^{f_w}$, so every finite
factor above $p$ is periodic with imaginary period
$2\pi i/\log p$, and makes a constant contribution to
the orders on the sequence in \eqref{eq:period}.
For a place over a different rational prime $p'$,
each of its eigenvalues gives an arithmetic progression of
poles of imaginary spacing $2\pi/\log q_w$.
Such a progression meets the sequence in \eqref{eq:period}
at most once: two intersections would give a nonzero
integral relation between $\log p$ and $\log p'$,
impossible by unique factorization. Only finitely many
local factors have any poles in the open half-plane,
and each has finitely many eigenvalues.
Hence eventually no factor over another rational prime
contributes. The good Euler product has no poles or zeros
there, as already noted, proving \eqref{eq:period}.
\end{proof}

For $s=2$, this determines
\[
       D_p=\max_{w\mid p}D_w
\]
from the global pole divisor: it is zero if the recovered
$p$-part has no poles in $\Rea z>1$, and otherwise twice
$D_p$ is its largest real part. This procedure is not
asserted to distinguish two places of $L$ over the
\emph{same} rational prime, whose imaginary periods are
commensurable. It recovers a maximum at each rational
prime and a pole divisor of the corresponding product,
not all the individual monodromy strings.

Consequently equality of the complete right-half-plane pole
divisors of two actual coefficient realizations, after a
common finite extension killing both finite Weil-inertial
images, implies equality of all these $D_p$ and transfers
weight--monodromy in both directions. For mere purity
transfer a right-half-plane holomorphy assertion for the
target suffices if the seed satisfies the conjecture.
Neither assertion of analytic compatibility is deduced
from equality of cofinite good factors alone.

\section{Concluding distinction}

The criterion is a finite quantitative instance of the
classical connection between inertia-invariant weights,
tensor powers and purity, combined with noncancellation
of actual complete finite Euler factors in a half-plane.
It is different from a pole-order argument at a single
critical point using cuspidal matching: here no reciprocity
is assumed and no critical-line information is used.
The remaining gap is to establish the complete finite
holomorphy in Theorem~\ref{thm:main} from independent
arithmetic inputs for the given variety and realization.
We make no claim that good-place reciprocity or a functional
equation supplies it, nor that the criterion proves
weight--monodromy for any new class of varieties.

\section*{Research direction and use of generative AI}
An Ju set the research direction and selected the problem area.
OpenAI's ChatGPT was used extensively for literature searches,
formulation of the results, proof development, drafting and revision.
The mathematical arguments and text were generated primarily by AI.
Separate AI-assisted checks do not constitute human peer review
or formal proof verification.

\end{document}